\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage{tikz}
\usetikzlibrary{plotmarks}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{gray}{.16}
\definecolor{slate}{gray}{.32}
\hypersetup{pdftitle={When does a regular polygon behave like a disk?},
 pdfauthor={Mack Grenfell},pdfsubject={A transition law for random smallest enclosing copies},
 linkcolor=black,citecolor=black,urlcolor=black}
\pdftrailerid{}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\thispagestyle{plain}
\begingroup\centering
{\fontsize{22}{26}\selectfont\bfseries\color{charcoal}
When does a regular polygon\\ behave like a disk?\par}
\vspace{8pt}{\large Mack Grenfell\par}
\vspace{2pt}{\small 16 December 2026\par}
\endgroup\vspace{12pt}
\begingroup\small\leftskip=1.5em\rightskip=1.5em\noindent
\textsc{Abstract.}
Take $n$ independent uniform points in a regular $q$-gon. Does a
smallest similar copy containing them fit inside the original?
For a disk the limiting probability is $1/2$. For polygons with
many sides, taking the sample limit first gives about $0.1463$.
As both $n$ and $q$ grow, we determine the joint limit at every scale. A single continuous
function of $2\pi^2n/q^2$ connects the two values. We compute the first correction at both ends. At each finite positive parameter, the limiting displacement, rotation and slack are independent conditional on fitting.\par\endgroup

\section{Two limits and the scale between them}

Let $K_q$ be a regular $q$-gon of inradius one. Given $n\ge2$
independent uniform points in $K_q$, minimise the scale of a translated,
rotated copy containing the sample. Write $P_n(K_q)$ for the probability
that at least one minimising copy lies in $K_q$. The question for a fixed regular polygon was posed by Dan~\cite{Dan}
after the disk calculation of abacaba~\cite{disk}.
Jandhyala~\cite{J}
gave a Poisson description for each fixed polygon and anticipated a
difference between the two orders of limits. The two iterated limits and the joint limit $1/2$ for
$n=o(q^2)$ were established in \cite{G}. Here we treat the regimes
$n/q^2\to c>0$ and $n/q^2\to\infty$, including the first correction
at both ends of the limiting curve.

\begin{theorem}\label{th:main}
Put $a_{n,q}=2\pi^2 n/q^2$. There is a continuous function $P$ on
$[0,\infty]$, real analytic on $(0,\infty)$, such that
\[
 P_n(K_q)=P(a_{n,q})+o(1)\qquad (\min(n,q)\to\infty).
\]
With $L=17/192+(\log 2)/12$, its endpoint expansions are
\[
 \begin{aligned}
 P(a)&=\tfrac12-\kappa a+o(a) &&(a\downarrow0),\\
 P(a)&=L+L/a+o(a^{-1}) &&(a\to\infty).
 \end{aligned}
\]
Here $\kappa=(45\log 2-28)/36=0.088656\ldots$ in the expansion at zero.
\end{theorem}

The expansions concern the limiting curve. They do not assert a
uniform rate of approximation by finite polygons. The sequential
result $P_n(K_q)\to P(a)$ whenever $\min(n,q)\to\infty$ and $a_{n,q}\to a$, proved below,
implies the first display by compactness of $[0,\infty]$.

The scale comes from two distances. The smallest relative radial depths
among the sample points have order $1/n$.
Over one face the radial function varies by order $1/q^2$.
At comparable scales the phase within the face survives in the limit.
We keep that phase as a mark on each arrival.

\medskip
\noindent\textbf{Two ways to see the change.}
At the disk end, three boundary contacts determine the rotation
to first order. At the polygon end, four contacts usually determine
the copy. A change of supporting face allows a third point to do the
work of two. The resulting gain in probability cancels a loss from
nearly flat configurations. What survives at first order is a change
in the space of copies that fit.

\newpage
\section{The limiting experiment}\label{sec:model}

For a fixed body, Kabluchko, Marynych and Molchanov
\cite[Theorem~4.1 and Corollary~4.3]{KMM} describe admissible
transformations by Poisson half-spaces. Here the body changes,
and the position within a face affects the response to rotation.

Take a Poisson process of rate two on the positive half-line, with
successive depths $z_i$. Independently mark each arrival with a uniform
unit vector $u_i$ and a uniform phase $x_i\in[-1/2,1/2)$, all choices
independent. Write $d(x)=\operatorname{dist}(x,\mathbb Z)$.

For $0\le a<\infty$ maximise
\begin{equation}\label{eq:critical}
 F_a(v,t)=\min_i\big\{z_i+u_i\cdot v+
                   a[d(x_i-t)^2-x_i^2]\big\}
\end{equation}
over $v\in\mathbb R^2$ and $t\in\mathbb R/\mathbb Z$. Use the centred
representative $|t|\le1/2$. A trial is a success when the maximum
$S_a$ is at least the following cost at a maximiser:
\[
 b_a(v,t)=|v|+a(|t|-t^2).
\]
When $a=0$ discard the rotation. At infinity the rotation is magnified
to a real variable $w$. Use instead
\[
 F_\infty(v,w)=\min_i\{z_i+u_i\cdot v-2x_iw\},
 \qquad b_\infty(v,w)=|v|+|w|.
\]
Write $P(a)$ for the probability of success in the corresponding
experiment. All these maxima are attained. Their values and the fit
events are measurable by the finite reduction below and compactness,
or by testing a countable dense set with vanishing tolerances.

The term $d(x_i-t)^2$ permits a change of nearest face. Dropping the
wrap and keeping only a linear change of height gives the problem at
infinity, which has no periodic phase in the optimisation. At finite
positive $a$, one can still solve each truncated instance whose directions
surround zero by linear programming. Subtract $at^2$ and use the minimum over $k=-1,0,1$ of
the planes
\[
 z_i+u_i\cdot v+a\big[k^2-2kx_i+2(k-x_i)t\big].
\]
After maximising over $v$ the result is concave and piecewise affine
in $t$, by projection of its polyhedral hypograph. Adding back $at^2$
gives a convex function on each affine piece. Only endpoints of these
pieces need be tested.

\section{From a polygon to the marked process}\label{sec:limits}

Use inradius one and write $h=2\pi/q$ and $A=a_{n,q}=nh^2/2$.
Take the outward normals $e_j=(\cos jh,\sin jh)$, $0\le j<q$.
The original polygon is given by $e_j\cdot y\le1$ for all $j$.
Measure a rotation in units of $h$, a translation in units of $1/n$
and a reduction in scale in the same units. Thus our candidate is
\[
     v/n+(1-s/n)R_{ht}K_q,\qquad -\tfrac12\le t\le\tfrac12 .
\]
The two endpoints give the same rotation of the polygon. A sample of
positive diameter admits a minimum by compactness, and its optimal $s$
belongs to $[0,n)$. The fitting event is measurable. Indeed, moving
each observation by at most $r$ changes the minimum scale by at most $r$,
since $K_q$ contains the unit disk. Compactness then makes the fitting
event relatively closed on samples of positive diameter.

\subsection*{Coupling the ordered points}
Let $T_i$ be the successive arrivals of a Poisson process of rate one.
Independently give them marks $(u_i,x_i)$ with independent uniform
coordinates on the unit circle and $[-1/2,1/2)$, respectively.
Take the limiting depths to be $z_i=T_i/2$. For $i\le n$, put
\begin{equation}\label{eq:depth-coupling}
 z_{ni}=n\left(1-\sqrt{1-T_i/T_{n+1}}\right),\qquad
 x_{qi}=h^{-1}\arctan\big(2x_i\tan(h/2)\big).
\end{equation}
Take $j_i$ with $e_{j_i}$ nearest $u_i$, put
$u_{qi}=R_{hx_{qi}}e_{j_i}$ and set
\[
     X_{ni}=\frac{1-z_{ni}/n}{\cos(hx_{qi})}\,u_{qi}.
\]
This gives a uniform sample ordered by increasing depth. Indeed, the
index of the face is uniform. Within its sector the density of the
angular coordinate $x$ is proportional to $\sec^2(hx)$ by polar area,
which gives exactly the inverse transform in \eqref{eq:depth-coupling}.
Independently, the square of the fraction of the radial distance to
the boundary is uniform on $[0,1]$. Given $T_{n+1}$, the earlier
arrivals divided by $T_{n+1}$ are the order statistics of $n$ uniforms
by the constant conditional density on the ordered simplex.
The strong law gives $T_{n+1}/n\to1$. Hence, for every fixed $i$,
almost surely
\[
     (u_{qi},x_{qi},z_{ni})\longrightarrow(u_i,x_i,z_i).
\]

\subsection*{The two geometric tests}
Write $e_j(t)=R_{ht}e_j$. Observation $i$ is enclosed precisely when
$s\le G_{ni}(v,t)$, where
\[
  G_{ni}(v,t)=\min_j\{n(1-X_{ni}\cdot e_j(t))+v\cdot e_j(t)\}.
\]
Maximise $G_n=\min_{i\le n}G_{ni}$ to get the optimal $s$.
At $v=0$ the nearest rotated normal gives exactly
\begin{align}
 G_{ni}(0,t)&=z_{ni}+(n-z_{ni})D_q(x_{qi},t),\label{eq:exactscore}\\
 D_q(x,t)&=1-\frac{\cos(hd(x-t))}{\cos(hx)}
   =\frac{h^2}2\big(d(x-t)^2-x^2\big)\big(1+O(h^2)\big).
   \label{eq:relative}
\end{align}
The relative error is uniform, including at vanishing differences,
by differentiating $y\mapsto\cos(h\sqrt y)$ on $[0,1/4]$ with the
derivative extended at zero. In particular,
$|d(x-t)^2-x^2|\le |t|$. This relative estimate matters when $A$
is unbounded.

For each fixed $i$ and bounded $v$ we have, uniformly in $t$,
\begin{equation}\label{eq:translation}
 G_{ni}(v,t)=G_{ni}(0,t)+u_i\cdot v+o(1).
\end{equation}
In fact, a normal attaining the translated minimum has scalar product
with $u_{qi}$ at least $\cos(h/2)-2|v|/(n|X_{ni}|)$ by comparison
with the nearest normal. Both normals tend to $u_i$, since
$|X_{ni}|\to1$. Bounding the translated minimum with these two normals
proves \eqref{eq:translation}.

For containment of the copy in the original polygon, the support
of $R_{ht}K_q$ along each $e_j$ is the same. The nearest vertex gives
\[
 H_q(t)=\frac{\cos(h(1/2-|t|))}{\cos(h/2)}
       =1+\frac{h^2}2(|t|-t^2)\big(1+O(h^2)\big).
\]
The exact fit test is therefore
\begin{equation}\label{eq:fit-test}
 s\ge B_n(v,t):=
     \frac{\max_j v\cdot e_j+n(H_q(t)-1)}{H_q(t)} .
\end{equation}
In particular, for bounded $|v|+A|t|$ this threshold is
$|v|+A(|t|-t^2)+o(1)$ uniformly.

\subsection*{A common finite set of constraints}
Partition the unit circle into five equal arcs. In each arc select
the first arrival with $3/8<x_i<1/2$ and the first with
$-1/2<x_i<-3/8$. All ten arrive almost surely. Write $M$ for the
largest of their depths. For any $v,t$, take the selected point in
the arc containing $-v/|v|$ whose phase has the sign of $t$, breaking
ties arbitrarily and choosing any arc for $v=0$. Then
\[
  u_i\cdot v\le-\cos(2\pi/5)|v|,\qquad
  d(x_i-t)^2-x_i^2=t^2-2x_it\le-|t|/4 .
\]
Thus for all finite $a\ge0$ the limiting score satisfies
\begin{equation}\label{eq:anchors}
  F_a(v,t)\le M-\tfrac14(|v|+a|t|).
\end{equation}
For $F_\infty(v,w)$ the same bound holds with $|w|$ in place of
$a|t|$, using the sign of $w$. The origin has positive score.
Every maximiser must therefore have $|v|+a|t|\le4M$ or
$|v|+|w|\le4M$, respectively. On these compact sets constraints with
$z_i>5M$ have score greater than $M$, so the maximum exists and
only finitely many observations matter.

This argument also bounds the exact polygon optimisers. For all
large $n,q$ the chosen phases $x_{qi}$ retain their signs and have
absolute value greater than $3/8$. For the selected observation use
the rotated normal nearest $u_{qi}$, whose difference from $u_i$
tends uniformly in $t$ to zero. Equations
\eqref{eq:exactscore}--\eqref{eq:relative} and $z_{ni}\to z_i$
then give
\[
   G_n(v,t)\le2M-\tfrac18(|v|+A|t|).
\]
This upper bound holds for all $v$, including unbounded translations,
because we have used a particular normal. Since $G_n(0,0)\ge0$,
every maximiser has $|v|+A|t|\le16M$. Conversely every observation,
regardless of depth, satisfies
\[
     G_{ni}(v,t)\ge z_{ni}-2A|t|-|v|
\]
by \eqref{eq:relative}. Consequently the maximisation can be restricted
to a finite initial segment independent of $n,q$. More generally, on
any fixed bounded range of $|v|+A|t|$ it suffices to take an index
with $z_i$ larger than twice the range bound plus $2M$ and use the
ordering and convergence of depths.

\subsection*{Passage to the maximum and to the event}
If $A\to a<\infty$, the scores $G_n$ and thresholds $B_n$ converge
uniformly on compact sets to $F_a$ and $b_a$, respectively, by the
finite reduction and \eqref{eq:exactscore}--\eqref{eq:fit-test}.
If $A\to\infty$, put $w=At$. On bounded $w$ every retained phase
is eventually away from the wrap of the circle, since $|x_i|<1/2$
almost surely. There
\[
   A\big(d(x_{qi}-w/A)^2-x_{qi}^2\big)
                  =-2x_{qi}w+w^2/A .
\]
The transformed domains exhaust the real line, and the same uniform
convergence holds to $F_\infty$ and $b_\infty$.

It follows that the optimum scores converge almost surely to $S_a$.
Indeed every sequence of maximisers has a convergent subsequence
by the bounds above, and its limit beats or ties each fixed competitor.
By Lemma~\ref{lem:unique} the limiting maximiser is unique for each fixed
parameter, apart from the immaterial rotation when $a=0$.
In that case the threshold also ignores the rotation. Thus even if
the finite polygon has several minimisers, all their thresholds approach
the same value, say $b_a^*$.

Subtract $z_1$ from all depths. This leaves the maximisers unchanged
and lowers the optimal score by $z_1$. The shifted process, including
its marks, is independent of $z_1$, an exponential variable of rate
two. Thus $S_a=b_a^*$ has probability zero. The indicators of fitting
converge almost surely and
\begin{equation}\label{eq:shift-fit}
   P_n(K_q)\longrightarrow P(a)
    =\mathbb E\exp\left[-2\big(b_a^*-(S_a-z_1)\big)_+\right].
\end{equation}
The same compactness proof on the limiting process itself shows
continuity of $P$ on $[0,\infty]$. Indeed \eqref{eq:anchors} gives a
common finite reduction, and for a parameter tending to infinity the
change of variable $w=at$ gives the same linear limit. Uniqueness and
avoidance of the fit boundary are needed only at the target parameter.

Finally, by \cite[Theorems~2 and~7]{G} the two iterated limits are
$1/2$ and $L$. For each $n$ choose $q_n\ge n$ with
$|P_n(K_{q_n})-n/(2n-1)|<1/n$, using the disk limit in Theorem~7 of
\cite{G}. To identify $P(\infty)$
choose for each $q$ an $n_q\ge q^3$ with
$|P_{n_q}(K_q)-p_q|<1/q$, where $p_q$ is the fixed-polygon limit.
These two diagonals yield $P(0)=1/2$ and $P(\infty)=L$.
Section~\ref{sec:direct} gives a direct calculation of both constants.

\section{Why the optimal rotation is unique}

At the critical scale the height as a function of rotation need
not be concave. We recover the winning rotation by differentiating
the \emph{value} of the problem with respect to the sampled points.

\begin{lemma}\label{lem:unique}
For each fixed $0<a<\infty$ the maximising pair $(v,t)$ is almost
surely unique. At $a=0$ the translation is unique. In the problem at
infinity both the translation and the rescaled rotation are unique.
\end{lemma}
\begin{proof}
Consider first a finite set of points for which zero is interior to
the convex hull of the slopes. The slopes are the vectors $u_i$ in
the translation problem and $(u_i,-2x_i)$ in the problem at infinity.
Almost surely no set of at most the ambient dimension of these vectors
has zero in its convex hull. In the plane this excludes antipodes.
In dimension three condition on the directions and use continuity of
the marks $x_i$. The assertions hold simultaneously for all finite
subsets of the cloud.

In each linear endpoint problem, and at fixed $t$ for the translation problem, the active slopes at a maximum have zero in their convex
hull, since otherwise strict separation gives an improving direction.
By the preceding general position, zero is interior to that hull.
Every nonzero displacement therefore lowers one of the active heights.
This proves uniqueness for fixed $t$ and also settles the two endpoint
problems.

For a finite cloud and $0<a<\infty$, hold the directions fixed. The
maximum $S_a$ is locally Lipschitz in all $(z_i,x_i)$, since each
input height has this property uniformly in $v,t$. By Rademacher's
theorem take a point of differentiability, as we may almost surely
by absolute continuity. Denote the derivatives by $g_i$ in $z_i$
and $h_i$ in $x_i$. Monotonicity and translation of all the heights
give $g_i\ge0$ and $\sum_i g_i=1$. Perturbing $z_i$ by $u_i\cdot b$
merely translates the optimiser. Thus $\sum_i g_i u_i=0$ and at least
three $g_i$ are positive.

At any winning $(v,t)$ and any index $i$ with $x_i-t\notin
\mathbb Z+1/2$, keep this pair fixed. Vary $x_i$ and compensate
in $z_i$ to keep its input height unchanged. The value of the
maximum cannot decrease in either direction along this curve. Hence,
writing $k$ for the nearest integer to $x_i-t$,
\[
 h_i=2a\big((x_i-t-k)-x_i\big)g_i=-2a(t+k)g_i .
\]
The phases are almost surely distinct, so each putative winner
excludes at most one index by the half-integer condition. Two
winners have a common usable index with $g_i>0$. The displayed ratio
then identifies their rotations modulo one. Uniqueness of the
translation finishes the finite proof.

The localisation in \eqref{eq:anchors} reduces the infinite problem
to a finite initial segment. For each deterministic segment length
the depth and phase coordinates have a joint density. Intersecting the
corresponding probability-one events avoids any conditioning on the
chosen segment.
\end{proof}

\section{Analyticity and finite determination}\label{sec:analytic}

For $a>0$ divide $z,v,S_a$ by $a$. This gives exactly the problem at
parameter one with arrival rate $2a$. Let $P_k(a)$ use just the points
up to depth $k$ in these new units, and set the indicator to zero if
the directions do not surround zero. Consider the ten boxes in
\eqref{eq:anchors}, now with depth at most $k/5$. Each has expected
count $ak/100$. If all are occupied the remaining points above $k$
are irrelevant. Thus for each integer $k\ge1$
\begin{equation}\label{eq:cutoff}
 |P(a)-P_k(a)|\le 10\exp(-ak/100).
\end{equation}
This gives finite-dimensional integrals with explicit error after
also bounding the tail of a Poisson variable of mean $2ak$.
Conditional on the count the unordered depths are independent uniforms
on $[0,k]$.

Each $P_k$ extends to an entire function by its Poisson series.
Use the cloud up to $k+1$ for both indicators, ignoring its last unit
for the shorter calculation. Taking absolute values of the series weights
at $\zeta\in\mathbb C$ replaces the rate by $2|\zeta|$ and costs a
factor $\exp(2(k+1)(|\zeta|-\Re\zeta))$. The indicators can differ only
if one of the ten boxes is empty. Hence
\[
 |P_{k+1}(\zeta)-P_k(\zeta)|
 \le10\exp\left(2(k+1)(|\zeta|-\Re\zeta)-|\zeta|k/100\right).
\]
The series of differences converges locally uniformly in
$\Re\zeta>(199/200)|\zeta|$. In particular $P$ is real analytic
at every positive argument.

\section{The position of a successful copy}\label{sec:fitlaw}

At the disk endpoint, the conditional density follows from the
joint law of Henze~\cite[Theorem~5.5]{H}. We give a common argument
that also applies when the rotation affects the optimum. Its translation has the same distribution throughout the
transition. Write $(V,T,S_a)$ for the optimal parameters and
$b_a(v,t)=|v|+c_a(t)$. When $a=\infty$ use $T$ for the rescaled
rotation on $\mathbb R$ and $c_\infty(t)=|t|$. When $a=0$ omit the
rotation altogether.

\begin{theorem}\label{th:fitlaw}
Given a successful fit, the translation $V$, rotation $T$ and slack
$S_a-b_a(V,T)$ are independent. Their densities with respect to
area, length and length, respectively, are
\[
  \frac{2}{\pi}e^{-2|v|},\qquad
  \frac{e^{-2c_a(t)}}{\int e^{-2c_a(r)}\,dr},\qquad
  2e^{-2y}\mathbf1_{\{y>0\}}.
\]
Here the rotation integral uses one period for $0<a<\infty$
and the real line for $a=\infty$. In particular the conditional
mean translation length is one. The conditional law of $S_a$ at the
two endpoints is gamma of rate two and shape three at zero, shape
four at infinity.
\end{theorem}

\begin{proof}
Allow signed depths for the moment. For $g=(v,t,s)$ transform a point by
\[
  (u,x,z)\longmapsto
    (u,x-t,z+u\cdot v+a[d(x-t)^2-d(x)^2]-s),
\]
where the phase is taken
modulo one. At infinity leave $x$ fixed and add $u\cdot v-2xt-s$
to the depth. At zero simply add $u\cdot v-s$. These transformations
preserve the product intensity extended to all real depths. They
compose by addition, since the squared-distance differences telescope.
Consequently the optimiser of a transformed cloud is the original
optimiser minus $g$.

For $0\le t\le1/2$, the difference $d(x-t)^2-d(x)^2$ is piecewise
affine in $x\in[-1/2,1/2]$. It increases up to $x=t-1/2$ and then
decreases. Its maximum is $t-t^2$. Reflection handles negative $t$.
Thus the depth increase before subtracting $s$ is at most $b_a(v,t)$,
including at infinity by $|2x|\le1$. A strict fit requires every
enclosed point to have positive depth.

Denote the half-space of nonnegative depths by $D_0$ and its image by
$D_g$. Let $\mu$ be the optimiser law for a Poisson process on $D_0$.
Consider a Borel set $B$ of parameters such that both $B$ and $B+g$
are contained in the strict fit region $s>b_a(v,t)$. For a cloud on
$D_g$, the probability of an optimiser in $B$ is $\mu(B+g)$. Such an
optimiser forces the cloud to lie in $D_0$ as well. Indeed the set of
points enclosed by a parameter in $B$ is contained in $D_0$ by the
fit condition. Conversely an optimiser in $B$ for a cloud on $D_0$
forces all points into $D_g$, by the fit condition for $B+g$
after applying the inverse transformation.

The two events therefore have a common probability factor from the
process on $D_0\cap D_g$, multiplied by the respective void probabilities
outside the intersection. These omitted regions have finite intensity.
Writing $\Lambda$ for intensity, we have
\[
   \Lambda(D_g\setminus D_0)-\Lambda(D_0\setminus D_g)=2s,
   \qquad \mu(B+g)=e^{-2s}\mu(B).
\]
The first identity follows by integrating the change of the lower depth
boundary. The terms involving $u$ and the phase difference have mean
zero, as does the term $-2xt$ at infinity.

Thus $e^{2s}\,d\mu$ agrees on any two translated sets inside the strict
fit region. It is a constant multiple of volume there, as can also be
seen by subdividing boxes in coordinate charts into equal cubes.
The boundary has probability zero by the first-gap argument and the
fit probability is positive by \eqref{eq:shift-fit}. Substituting
$s=|v|+c_a(t)+y$ and normalising proves the density formulas.
In polar coordinates $|V|$ has density $4r e^{-2r}$ for $r>0$.
The endpoint laws follow by adding the independent gamma variables.
\end{proof}

\section{Stability at the two ends}\label{sec:rates}

Use the same cloud for all parameters. In increasing order of arrival
write $E=z_1$ and $r_i=z_i-E$. The shifted cloud consists of one
marked point at zero and an independent marked process on $(0,\infty)$
of rate two. It is independent of $E$, which is exponential of rate two.
Use tildes for the objectives and scores with $r_i$ in place of $z_i$.
The optimisers are unchanged. Write $v_0$, $(v_a,t_a)$ and
$(v_\infty,w_\infty)$ for the optimisers, with $w_a=at_a$ for the
centred representative. Put
\[
 B_0=|v_0|,\quad B_a=|v_a|+|w_a|-w_a^2/a,\quad
 B_\infty=|v_\infty|+|w_\infty|.
\]
In case of ties use the least boundary among the maximisers.
Conditioning on the shifted cloud gives
\begin{equation}\label{eq:gaprate}
 P(a)=\mathbb E\exp\{-2(B_a-\widetilde S_a)_+\}.
\end{equation}
The function of $B_a-\widetilde S_a$ here is $2$-Lipschitz.

\paragraph{A common finite set.}
Write $g_i=(u_i,-2x_i)$. Partition the circle into eight equal arcs.
In each arc require one point with last coordinate of $g_i$ at
least $3/4$ and one with that coordinate at most $-3/4$.
Let $T$ be one plus the time by which the positive part of the shifted
process has met all sixteen requirements. It has an exponential tail.
Choosing the arc containing the direction opposite $v$ gives
\[
 \widetilde F_\infty(v,w)\le T-(|v|+|w|)/\sqrt2 .
\]
For $|w|\le a/2$,
\begin{equation}\label{eq:unwraprate}
 \widetilde F_a(v,w/a)\le
 \widetilde F_\infty(v,w)+w^2/a
 \le T-(|v|+|w|)/5.
\end{equation}
The first inequality follows by using the lift $x_i-w/a$ in each
squared distance. All shifted scores are nonnegative by testing zero.
Thus every optimiser lies in $|v|+|w|\le5T$, taking $w=0$ at zero.
On this set only points of $J=\{i:r_i\le12T\}$ matter, since
$d^2$ is $1$-Lipschitz on the circle and the first point gives an
upper bound $5T$. This localisation also holds for the planar
objective after adding arbitrary offsets of modulus at most $1/4$
to its individual planes. Its maximum is at least $-1/4$ and it
is bounded above by $T-|v|/\sqrt2+1/4$.

Let $\mu$ be the law of $g_i$. For $k\ge1$ and a nonnegative function
$b$ nondecreasing in its time argument, we will use
\begin{equation}\label{eq:insert-rate}
 \mathbb E\sum_{i_1,\ldots,i_k\in J}^{\ne}
 b(T,g_{i_1},\ldots,g_{i_k})
 \le \mathbb E\left[\big((24T)^k+k(24T)^{k-1}\big)
       \int b(T,\mathbf g)\,d\mu^k(\mathbf g)\right].
\end{equation}
Indeed integrate the selected positive arrivals as extra points with
measure $2\,dr\,d\mu$. This identity follows on a bounded interval
by conditioning on the Poisson count and cancelling its falling
factorial against the factorial in the Poisson mass. One may condition
also on the exterior and then increase the interval. Removing the
selected points can only increase $T$, so use that larger time both
in $b$ and in the cutoff $12T$. The second term allows one of the
$k$ points to be the independent point at zero.

\begin{lemma}\label{lem:zero}
There is an integrable random variable $Z$ depending only on the
shifted cloud such that for every $0<a\le1$ and every maximising
pair,
\[
  |v_a-v_0|\le aZ,\qquad 0\le S_a-S_0\le a/4 .
\]
In particular $|P(a)-P(0)|=O(a)$.
\end{lemma}
\begin{proof}
The score bounds follow by taking $t=0$ and by $0\le d^2\le1/4$.
Fix $t$ and vary the offsets
$\lambda[d(x_i-t)^2-x_i^2]$ from $\lambda=0$ to $\lambda=a$.
At a planar maximum the active directions contain zero in their
convex hull, since otherwise a small step improves every active
constraint. Almost surely there are no antipodal pairs, so an
active triple surrounds zero strictly and the maximum is unique.
For such a triple $I=\{i,j,k\}$ put
\[
 A_I=|\det(u_j-u_i,u_k-u_i)|,\qquad
 Z=2\sum_{\substack{I\subset J,\ |I|=3\\
             0\in\operatorname{int}\operatorname{conv}\{u_i:i\in I\}}}
             A_I^{-1}.
\]
While the triple determines the maximum, subtracting its first
plane from the other two gives a centre affine in $\lambda$ with
speed at most $2/A_I$ by Cramer's rule. Each triple is feasible
on an interval, by linear inequalities. These finitely many
intervals cover $[0,a]$, and the centres agree on overlaps.
The resulting bound is uniform in $t$, so it applies to $t_a$.

For three independent directions surrounding zero, the cyclic gaps
are less than $\pi$ and $A_I$ is the sum of their sines. If
$A_I<\varepsilon$ for small $\varepsilon$, two gaps must be within
$O(\varepsilon)$ of $\pi$ and the third within $O(\varepsilon)$ of
zero, since the gaps sum to $2\pi$. After fixing the first direction
this has probability $O(\varepsilon^2)$. Hence the reciprocal with
the enclosure indicator is integrable. Equation~\eqref{eq:insert-rate}
gives $\mathbb E Z<\infty$. Finally
$|B_a-B_0|\le a(Z+1/4)$, so apply \eqref{eq:gaprate}.
\end{proof}

\begin{proposition}\label{prop:infrate}
As $a\to\infty$, with probability $1-O(a^{-1})$,
\[
 (v_a,w_a)=(v_\infty,w_\infty),\qquad
 S_a=S_\infty+w_\infty^2/a .
\]
Moreover $\mathbb E|S_a-S_\infty|+|P(a)-P(\infty)|=O(a^{-1})$.
\end{proposition}
\begin{proof}
Exclude the event $\mathcal D$ that some $i\in J$ satisfies
$1/2-|x_i|\le5T/a$ or that some distinct $i,j,k\in J$ satisfy
\[
          |\det(g_i,g_j,g_k)|\le100T/a .
\]
For independent marks the probability of determinant at most
$\varepsilon$ in absolute value is $O(\varepsilon)$. Indeed condition
on the three planar directions and put
$M=\max_{i<j}|\det(u_i,u_j)|$ for these three. In the determinant
expansion a uniform last coordinate has coefficient of modulus $M$.
The conditional probability is at most $\varepsilon/M$.
Fixing one direction shows that $\Pr(M<s)=O(s^2)$ as $s\downarrow0$,
so $\mathbb E(1/M)<\infty$. The first exclusion has probability
at most $10T/a$ for a fresh mark at fixed $T$. Thus
\eqref{eq:insert-rate}, also with the indicators multiplied by $T$,
gives
\[
          \mathbb E[(1+T)\mathbf1_{\mathcal D}]=O(a^{-1}).
\]

Off $\mathcal D$ the entire set $|v|+|w|\le5T$ is in the centred
domain and the first inequality in \eqref{eq:unwraprate} is an
equality throughout it. Write $y=(v,w)$ and
$y_*=(v_\infty,w_\infty)$. The active gradients at $y_*$ contain
zero in their convex hull. Since every triple has nonzero
determinant, four of them form a tetrahedron containing zero
strictly. Each face plane has distance from zero greater than
$100T/(8a)$, by the determinant formula for distance and
$|g_i-g_j|\le2\sqrt2$. Hence the tetrahedron contains a Euclidean
ball of radius $12T/a$ centred at zero. Comparing just these four
planes gives
\[
 \widetilde F_\infty(y)\le\widetilde S_\infty-(12T/a)|y-y_*|.
\]
On the localised set the added term $w^2/a$ is $(10T/a)$-Lipschitz.
It cannot change the optimiser. This proves the claimed identities.
On this good event the boundary decreases by $w_\infty^2/a$.
On $\mathcal D$ both shifted scores lie in $[0,T]$ and both
boundaries in $[0,5T]$. The expectation bound now follows from
$\mathbb E T^2<\infty$ and \eqref{eq:gaprate}.
\end{proof}

\section{The first change from the disk}\label{sec:slope}

Only three contacts are needed for the derivative.
Give three directions on the unit circle joint density proportional to
\[
 \left|\det\left[(1,u_i^\top)\right]_{i=1}^3\right|\,
 {\bf1}_{\{0\in\operatorname{int}\operatorname{conv}(u_1,u_2,u_3)\}}
\]
relative to product uniform measure. In other words, reject triples
not surrounding the origin and weight the rest by triangle area.
Let $\lambda_i$ be the barycentric coordinates of zero in this triangle.
Independently sample three uniform phases $x_i$ on the circle of
circumference one. With $\ell(y)=d(y)(1-d(y))$ define
\begin{equation}\label{eq:slope}
 \kappa=\mathbb E\min_{1\le j\le3}
                 \sum_{i=1}^3\lambda_i\ell(x_i-x_j).
\end{equation}
We will prove $P'(0+)=-\kappa$.

\subsection*{The contact law on a fit}
The unmarked calculation is the planar uniform case of
Henze~\cite[Theorem~5.5 and its proof]{H}, with the restriction $s>|v|$.
We keep the phases and the three directions to analyse the perturbation.
At zero there are almost surely exactly three contacts. At least
three are needed to surround zero, and four simultaneous equalities
are excluded by absolute continuity of the depths. For a proposed
triple the equations are $z_i=s-u_i\cdot v$. When its directions
surround zero and $s>|v|$, all three depths are positive. The triple
then gives the optimum precisely if no other point satisfies
$z<s-u\cdot v$. This forbidden set has mean count $2s$ by angular
averaging. Thus on a fit the joint measure of contacts and optimum
is proportional to
\[
 {\bf1}_{\{s>|v|\}}e^{-2s}\,ds\,dv
 \ \left|\det\left[(1,u_i^\top)\right]_{i=1}^3\right|
 {\bf1}_{\{0\in\operatorname{int}\operatorname{conv}(u_1,u_2,u_3)\}}
 \prod_{i=1}^3 d\sigma(u_i)\,dx_i ,
\]
where $\sigma$ is uniform probability measure and contacts are labelled
in a uniformly random order. The determinant is the absolute Jacobian of $(s,v)\mapsto(z_1,z_2,z_3)$. To see the Poisson factor directly, restrict to $s\le R$
and points of depth at most $2R$, condition on their number and sum
over unordered triples. The binomial choice of three cancels the
corresponding factorials in the Poisson series, leaving the void
probability for the remaining points and a constant independent of
the triple. Let $R$ increase. In particular on a fit the direction of $v$ is uniform and
independent of the three randomly labelled pairs $(u_i,x_i)$.

\subsection*{Differentiating the optimum}
On a fixed realisation denote the three disk contacts by indices
$1,2,3$ locally, without implying depth order. For all sufficiently
small $a>0$, uniformly in $t$, these same three contacts solve the
translation problem at fixed $t$. Indeed the other relevant constraints
have positive slack and only finitely many need be considered by
\eqref{eq:anchors}. The solution to the three equations changes by
$O(a)$ uniformly in $t$ and its active directions still surround zero.
Write
\[
 f_i(t)=d(x_i-t)^2-x_i^2,\qquad
 H(t)=\sum_i\lambda_i f_i(t),\qquad
 f_i(t)+u_i\cdot V(t)=H(t).
\]
The new score and translation at fixed $t$ are exactly
$S_0+aH(t)$ and $v_0+aV(t)$. Between consecutive half-turns
$t=x_j+1/2$ modulo one, $H$ is strictly convex. Its maximum is
therefore at one of those three phases. It is almost surely unique,
since a tie would violate Lemma~\ref{lem:unique} for every sufficiently
small positive rational $a$. Write $t_*$ for this maximiser.

Return to depth order and put $D_a=b_a^*-(S_a-z_1)$. Almost surely
$D_0>0$. Indeed $S_0-z_1\le u_1\cdot v_0\le |v_0|$, and equality
would require $v_0$ to lie on a prescribed ray. Conditional on the
directions each possible contact triple gives $v_0$ an absolutely
continuous law by the invertible three-equation system. A countable
union suffices. It follows that
\[
 D'_0=\ell(t_*)-H(t_*)+
                   \frac{v_0}{|v_0|}\cdot V(t_*) .
\]
Lemma~\ref{lem:zero} bounds $|D_a-D_0|/a$ by an integrable random
variable, since the change in score is at most $a/4$ and the rotation
penalty at most $a/4$. Differentiating \eqref{eq:shift-fit} by
dominated convergence gives
\[
 P'(0+)=-2\mathbb E[e^{-2D_0}D'_0]
        =-2P(0)\,\mathbb E[D'_0\mid\text{fit at zero}].
\]
The second equality uses independence of the first depth from the
shifted process, which determines $D'_0$. Under the fitted law the
last dot product has mean zero by the independent uniform direction
of $v_0$.

\subsection*{Evaluating the variation}
A common rotation of all three phases rotates $t_*$ by the same
amount. It changes $H$ by a translation of its argument and an additive
constant. Thus $t_*$ is uniform and $\mathbb E\ell(t_*)=1/6$.
Since $d(y-1/2)^2=1/4-\ell(y)$,
\[
 H(t_*)=\tfrac14-\sum_i\lambda_i x_i^2-
                 \min_j\sum_i\lambda_i\ell(x_i-x_j).
\]
Taking expectations gives $\mathbb EH(t_*)=1/6-\kappa$ and proves
the formula since $2P(0)=1$.

\subsection*{Integrating out the phases}
Set $s_i=1-2\lambda_i$. These numbers sum to one and are positive
almost surely. Indeed $\lambda_i<1/2$ by the strict triangle
inequality applied to $\sum_j\lambda_j u_j=0$ with distinct directions. Write $d_i$ for the length of the arc between the
other two phases that omits phase $i$, and set $R_i=\prod_{j\ne i}d_j$.
The gaps are uniform on the unit simplex, independently of the
directions. Indeed, fix one phase at zero and sort the other two.
Each of their two possible orders gives the same uniform law.
For $i\ne j$ we have $\ell(x_i-x_j)=R_i+R_j$. Thus the cost at
phase $j$ is $\sum_i\lambda_iR_i+s_jR_j$. The first term has
conditional mean $1/12$.

To integrate the minimum in the second term, write $d_i=Y_i/\sum_k Y_k$
with independent rate-one exponentials. The sum is independent of
the gaps and has second moment $12$. Index $i$ minimises $s_iR_i$
exactly when $Y_i/s_i$ is largest. Conditioning on $Y_i=s_it$
and integrating gives, with $p=s_1s_2s_3$,
\begin{align*}
 12\,\mathbb E[\min_i s_iR_i\mid s]
 &=\sum_i s_i^2\int_0^\infty e^{-s_it}
       \prod_{j\ne i}\big[1-(1+s_jt)e^{-s_jt}\big]\,dt\\
 &=1-\sum_{i<j}\left(s_i+s_j-\frac{s_is_j}{s_i+s_j}\right)
       +\sum_i s_i^2(2-s_i)+2p\\
 &=p\left(\sum_i\frac{1}{1-s_i}-1\right).
\end{align*}
Here $\int_0^r y e^{-y}\,dy=1-(1+r)e^{-r}$.

\subsection*{Integrating out the directions}
Write the three angular gaps opposite the respective directions
as $\pi-2x,\pi-2y,\pi-2z$. Surrounding zero means $x,y,z>0$
and $x+y+z=\pi/2$. Before the determinant weight the density
is constant, by the same gap argument. The absolute determinant is
$\sin(2x)+\sin(2y)+\sin(2z)=4C$, with
$C=\cos x\cos y\cos z$. Consequently
\[
 \lambda_1=\frac{\sin(2x)}{4C},\qquad
 s_1=\tan y\tan z,\qquad
 p=(\tan x\tan y\tan z)^2
\]
and similarly by symmetry. With integrals over this triangle
in $dx\,dy$, put
\[
 I=\int C=\frac{3\pi}{16},\qquad
 J=\int Cp=\int\prod_{r\in\{x,y,z\}}(\sec r-\cos r),
\]
\[
 K=\int\frac{Cp}{1-s_1}=\int\tan x\sin^2 y\sin^2 z.
\]
For $b=\pi/2-x$ the inner integrals are
\begin{align*}
 \int_0^b(\sec y-\cos y)(\sec z-\cos z)\,dy
 &=-\frac{2\sin^2 x}{\cos x}\log\sin x
     -\frac32 b\sin x+\frac12\cos x,\\
 \int_0^b\sin^2 y\sin^2 z\,dy
 &=b\left(\frac18+\frac14\sin^2 x\right)-\frac3{16}\sin(2x).
\end{align*}
For the first use $\sec y\sec z=(\tan y+\tan z)/\sin b$.
On $(0,\pi/2)$ we have
\[
 \int b\tan x\,dx=\frac{\pi}{2}\log2,\qquad
 \int b\sin x\cos x\,dx=\frac{\pi}{8},
\]
\[
 \int\frac{\sin^4 x}{\cos^2 x}\log\sin x\,dx
      =-\frac{5\pi}{8}+\frac{3\pi}{4}\log2.
\]
The last follows by writing the coefficient as
$\sec^2 x-2+\cos^2 x$, integrating by parts and using
$\int_0^{\pi/2}\log\sin x\,dx=-(\pi/2)\log2$.
Substitution gives
\[
 J=\frac{\pi}{16}(25-36\log2),\qquad
 K=\frac{\pi}{16}(3\log2-2).
\]
Putting these evaluations together yields
\[
 \kappa=\frac1{12}\left(1+\frac{3K-J}{I}\right)
       =\frac{45\log2-28}{36}.
\]

\section{The first correction at infinity}\label{sec:farcorrection}

In fact
\begin{equation}\label{eq:farcorrection}
     P(a)=P(\infty)(1+a^{-1})+o(a^{-1}).
\end{equation}
The term of order $a^{-1}$ has two sources besides the change in the
fit boundary. Some local maxima with four smooth contacts cease to be
global maxima. New maxima appear at a phase where a contact changes
its nearest integer. We show that these two changes cancel to first order.

\subsection*{Counting contacts}
Work in coordinates $(v,w)$ with $w=at$ and period $a$. At a proposed
optimum of score $s$, shift the cloud to that optimum, subtracting $s$
from its depths as in Section~\ref{sec:fitlaw}. The contacts now have
depth zero. In these coordinates write $b=-2x$, so a smooth contact
has gradient $g=(u,b)$ where $b$ ranges from $-1$ to $1$. A contact
at the change of nearest integer, called a cusp here, gives the two
gradients $(u,1)$ and $(u,-1)$. Locally each height is the minimum
of its tangent planes plus the common term $w^2/a$, in displacement
coordinates. The origin is a strict local maximum exactly when zero
is interior to the convex hull of the active gradients. Indeed strict
enclosure dominates the quadratic near zero. Otherwise a separating
direction gives a local increase if its last component is nonzero.
A purely planar separating direction is excluded by strict planar
enclosure, necessary at any maximum since no two directions are antipodal.

Almost surely an optimum thus has either four smooth contacts or
three contacts, one a cusp. Distinct phases exclude simultaneous cusps.
Work on a half-open period, cutting it only at the phases where one of the selected contacts changes nearest integer. Within each resulting interval, four contact
equations have affine differences in the three displacement coordinates.
The nonsingular system has at most one solution there, and a singular
system is almost surely inconsistent by absolute continuity of the
depths. Keep all solutions across intervals for the global test. At a prescribed active cusp three equations determine the translation
and score. In either case one more equality has probability zero.
These assertions apply to all finite subsets.

Use fresh independent marks and an independent residual Poisson
cloud of positive depths, of the original intensity. For four smooth
contacts at zero let
\[
 \Delta=|\det(g_2-g_1,g_3-g_1,g_4-g_1)|,\qquad
 J_a=\mathbb E[\Delta\,\mathbf1_{\{\text{strict enclosure and no improvement}\}}].
\]
Here strict enclosure refers to their gradients, and no improvement
means that, with the residual cloud included, there is no displacement
of positive score. Write $J_\infty$ for the same expectation without
the no-improvement condition, which is automatic in the linear problem.
For three contacts let
\[
 A=|\det(u_2-u_1,u_3-u_1)|,\quad
 U=\{0\in\operatorname{int}\operatorname{conv}(u_1,u_2,u_3)\}.
\]
Give the first contact the cusp phase and the other two independent
uniform phases. Define $C_a$ using $A$ and the same two conditions
as for $J_a$, now for these three contacts. Write $C_*$ for the
expectation with strict enclosure alone. With
\[
 I_a=\int_{-a/2}^{a/2}\exp\{-2(|w|-w^2/a)\}\,dw
\]
the counting formulas are
\begin{equation}\label{eq:farcount}
 P(a)=\frac{\pi}{6} I_a\left(J_a+\frac{6}{a}C_a\right),
 \qquad P(\infty)=\frac{\pi}{6}J_\infty .
\end{equation}

Here is the counting argument. Work before subtracting the first
arrival time. For each original mark $(u,x)$ and a strict fitting
proposal $(v,w,s)$ let $\theta$ be the centred representative of
$x-w/a$. The constraint on the depth is
\[
 z\ge h(u,x)=s-u\cdot v-a(\theta^2-x^2)>0 .
\]
Averaging $h$ over the marks gives $s$. The void probability below
this graph is $e^{-2s}$. Independently, the process above the graph
maps by $(u,x,z)\mapsto(u,\theta,z-h(u,x))$ to a fresh process on
all positive depths. Hence we may use the stated residual process
to test for any better copy, whether that competitor fits or not.
For four contacts change the four depths to $(s,v,w)$ at fixed
original marks. The row of the derivative of $h$ is
$(1,-u^\top,2\theta)$, so the Jacobian is $\Delta$. The counting factor
is $2^4/4!$. Work separately on each interval of smoothness,
then translate the phases by $-w/a$. For a cusp at contact one,
change its original phase to $w$ with Jacobian $1/a$ and the
three depths to $(s,v)$ with Jacobian $A$. The counting factor
is $2^3/2!$ since the cusp is distinguished. These counts follow
by the same Poisson insertion identity used in
\eqref{eq:insert-rate}, before enlarging any cutoff.
The no-improvement test counts only the unique global maximum.
Integrating $e^{-2s}$ over $s>|v|+|w|-w^2/a$ gives $\pi I_a/4$
after integration in $v,w$. At infinity the same calculation uses
four smooth contacts and $\int_{\mathbb R}e^{-2|w|}\,dw=1$.
This proves \eqref{eq:farcount}.

Couple all $a$ with the same residual process. Use that process
alone for the time $T$ in \eqref{eq:unwraprate}, so every improving
displacement $y=(v,w)$ satisfies $|v|+|w|\le5T$. If the gradients at
a cusp contain a ball of radius $\rho>0$ about zero in their convex
hull, both lifts at the cusp are available as upper bounds. The
contact score is therefore at most $-\rho|y|+w^2/a$. For $a>5T/\rho$
it is negative throughout this bounded region except at zero. Thus
in the combined cloud the origin eventually wins globally. Since
$A\le4$, dominated convergence gives $C_a\to C_*$.

On $U$ let $\lambda_i$ be the barycentric coordinates of zero.
Write $f$ for the conditional density at zero of
$\sum_{i=1}^3\lambda_i b_i$ with three independent uniform
$b_i$ on $[-1,1]$. The cusp strictly encloses precisely when
$|\lambda_2b_2+\lambda_3b_3|<\lambda_1$ on $U$. Its conditional
probability is $2\lambda_1 f$ by conditioning on $b_2,b_3$.
The largest weight is at least $1/3$, so convolution with its
uniform density gives $f\le3/2$. By symmetry
\begin{equation}\label{eq:far-cusp}
             C_*=\tfrac23\mathbb E[A\mathbf1_U f].
\end{equation}

\subsection*{Loss through a nearly flat face}
We prove
\begin{equation}\label{eq:far-loss}
       \lim_{a\to\infty} a(J_\infty-J_a)
                =4\mathbb E[A\mathbf1_U f].
\end{equation}
Whenever strict enclosure holds and some displacement improves,
one of the four faces satisfies
$|\det(g_i,g_j,g_k)|\le100T/a$. Indeed the radius argument of
Proposition~\ref{prop:infrate} applies directly to the four planes.
Their unwrapped values are upper bounds, so no exclusion concerning
phases is needed. Assign the loss to the face with least absolute
determinant. Ties have measure zero. Consider the contribution of
face $123$, the other three being identical by symmetry.

Condition on its three planar directions. Let $D=\det(g_1,g_2,g_3)$
and eliminate the last coordinate $b_j$ whose coefficient in $D$
has largest absolute value $M$. Use $D=\xi/a$ as integration variable.
After multiplication by $a$ the measure in this coordinate is
$d\xi/(2M)$ on the allowed interval. We can apply dominated convergence
over the remaining variables and $\xi$, since $\Delta$ is bounded,
$|\xi|\le100T$ on the assigned event, $T$ is independent of the
contacts, and $\mathbb E(1/M)<\infty$ as in Proposition~\ref{prop:infrate}.

Except on null sets, the limiting point $D=0$ either lies outside
the coordinate interval or in its interior. In the latter case the
other three face determinants are nonzero there. Indeed any two of
the first three planar directions are linearly independent almost
surely and $g_4$ has probability zero of lying in their common
limiting plane. For strict enclosure to persist we need $U$:
at $D=0$ the only possible convex combination giving zero is on
face $123$. On $U$ put $\beta=\sum_{i=1}^3\lambda_i b_i$, so
$|D|=A|\beta|$ and $M=A\lambda_j$. Let $b_i^*$ be the limiting values,
and define $p\in\mathbb R^2$ and $n=(p,1)$ by
\[
            u_i\cdot p+b_i^*=0,\qquad i=1,2,3 .
\]
Write $\epsilon=\operatorname{sgn}(g_4\cdot n)$. For fixed
$\xi\ne0$ and large $a$ strict enclosure holds precisely on the
side $\epsilon \beta<0$. This follows from the sign of the fourth
barycentric coordinate, the other three remaining positive by
continuity. More explicitly, with $u_i\cdot p_a+b_i=\beta$ for
$i\le3$, the fourth barycentric coordinate is
$-\beta/(g_4\cdot(p_a,1)-\beta)$. Set $k=|\xi|/A$ on this side, so $\beta=-\epsilon k/a$.

The limiting ray of possible improvement is $y=\epsilon r n$ for
$r>0$. The first residual constraint it meets in the linear problem
occurs at
\[
 \tau=\inf_{(z,g):\,\epsilon g\cdot n<0}
                   \frac{z}{-\epsilon g\cdot n}.
\]
Given the contacts this is exponential of rate
$2\mathbb E_g(-\epsilon g\cdot n)_+=\mathbb E_g|g\cdot n|$ by
symmetry of a fresh mark. In particular, with $m(n)=\mathbb E_g|g\cdot n|$,
\[
 \Pr(\tau>r\mid n,g_4)=e^{-m(n)r},\qquad
 \mathbb E[\tau\mid n,g_4]=1/m(n).
\]
The rate is positive since the last component of $n$ is one.
We claim that the improvement indicator
converges almost surely to $\mathbf1_{\{\tau>k\}}$.

If $\tau>k$, choose $k<r<\tau$. Let $p_a$ solve
$u_i\cdot p_a+b_i=\beta$ for $i=1,2,3$, so $p_a\to p$.
At $y=\epsilon r(p_a,1)$ the first three heights equal
$r(r-k)/a>0$. The fourth and the residual constraints are
strictly positive for large $a$. Indeed only finitely many residual
points matter on a bounded set by the Lipschitz bound on $d^2$.
All these phases and the four smooth contact phases stay off the
cut for large $a$ almost surely.

Conversely any sequence of improving displacements $y=(v,w)$
is bounded by $5T$. Every limit of $y/|y|$ has nonnegative
dot products with the four limiting gradients since
$w^2/(a|y|)\le5T/a$ in the unwrapped upper bounds. The first three have a strictly positive
dependence and span a plane, and the fourth fixes the sign.
Hence the limiting direction is $\epsilon n/|n|$. For large $a$,
$\epsilon w>0$. Taking the $\lambda_i$-average of the first three
unwrapped heights forces $\beta w+w^2/a>0$, so $|w|>k$.
A convergent subsequence gives a point on the limiting ray with
$r\ge k$ satisfying every residual linear constraint. Thus
$\tau\ge k$, and equality has probability zero. This proves the claim.

At $D=0$, $\Delta=A|g_4\cdot n|$. Integrating the limiting indicator over the allowed
sign of $\xi$ gives length $A\tau$. Averaging over the residual
cloud and $g_4$ cancels the two factors since
$\mathbb E[|g_4\cdot n|\tau\mid n]=1$. Thus after integrating out
$\xi$, $g_4$ and the residual cloud we obtain $A^2/(2M)$ on $U$
when $|b_j^*|<1$, and zero otherwise. The remaining two marks
give $|b_j^*|<1$ with probability $2\lambda_j f$ conditional on
the planar directions. Since $M=A\lambda_j$, the contribution of
this face is $\mathbb E[A\mathbf1_U f]$, proving \eqref{eq:far-loss}.

Equations \eqref{eq:far-cusp} and \eqref{eq:far-loss} cancel the
first-order contact terms in \eqref{eq:farcount}. Finally
$a(I_a-1)\to\int_{\mathbb R}2w^2 e^{-2|w|}\,dw=1$,
using $2w^2e^{-|w|}$ as a majorant for the difference quotient
on $|w|\le a/2$ and an exponentially small tail.
This proves \eqref{eq:farcorrection}.

\newpage
\section{An independent check of the endpoint constants}\label{sec:direct}

We can recover both constants from the limiting process alone.
This removes any dependence on the fixed-polygon limit theorem.
At either endpoint let $D=2,3$ be the dimension of the optimisation
variable $y$, with slopes $g=u$ or $g=(u,-2x)$, respectively.
Let $K$ be the unit ball for the cost $b$, which is $|v|$ or
$|v|+|w|$. Almost surely exactly $D+1$ planes meet at the maximum
by general position. A proposed tuple gives a fitted optimum if
its slopes surround zero, $s>b(y)$, and no other arrival has
$z<s-g\cdot y$. The last event has probability $e^{-2s}$.

As in Section~\ref{sec:slope}, changing the contact depths to
$(s,y)$ gives the absolute determinant with rows $(1,g_i^\top)$.
On enclosure it equals the sum of absolute maximal minors of the
slope matrix by the cofactor relation. Of the $2^{D+1}$ independent
sign choices for the rows $g_i^\top$, exactly two give enclosure:
the unique linear dependence must have all coefficients of one sign.
The slope law is symmetric and the absolute minors are unchanged.
Integrating in $y,s$ now gives
\[
 \frac{2^{D+1}}{(D+1)!}
    \int_0^\infty |K|s^De^{-2s}\,ds=\frac{|K|}{D+1},
 \qquad P=\frac{|K|}{2^D}\mathbb E|\det(g_1,\ldots,g_D)|.
\]
At zero this gives $(\pi/4)(2/\pi)=1/2$.

At infinity $|K|=2\pi/3$. Up to rotation and independent signs the
three directions have angles $0,\theta,\phi$ with $\theta,\phi$
independent uniforms on $[0,\pi]$. Put
$A=|\sin(\theta-\phi)|$, $B=\sin\phi$, $C=\sin\theta$.
The determinant conditional on the directions is distributed as
$AU+BV+CW$ with independent uniforms on $[-1,1]$.
These coefficients are the sides of a triangle of circumradius
$1/2$, by the sine rule applied to the three angular gaps modulo
$\pi$. With $S=A+B+C$, integrating the absolute value successively
in the three uniforms gives
\[
 \frac{S^4-\sum_{\rm cyc}(S-2A)^4}{96ABC}
 =\frac{S}{4}+\frac{ABC+\sum_{\rm cyc}(A-B)^2/C}{12}.
\]
Indeed an iterated third primitive of $|x|$ is $x|x|^3/24$.
The equality follows on expanding and using Heron's identity
$2\sum_{\rm cyc}A^2B^2-\sum_{\rm cyc}A^4=4A^2B^2C^2$.

Splitting the $\phi$ integral at $\theta$ gives
$\pi\mathbb E[AB\mid\theta]=\sin\theta+(\pi/2-\theta)\cos\theta$.
Thus $\mathbb E ABC=3/(4\pi)$ and
\[
 \pi\mathbb E\frac{(A-B)^2}{C}
 =\int_0^\pi\!\big[\csc\theta-(1-2\theta/\pi)\cot\theta\big]\,d\theta
 -2=4\log2-2 .
\]
For the integral, combine the endpoint terms of $\log\tan(\theta/2)$
and $-(1-2\theta/\pi)\log\sin\theta$ before taking limits.
By symmetry $\mathbb E|\det(g_1,g_2,g_3)|=(17/16+\log2)/\pi$.
Multiplying by $\pi/12$ yields $L$.

\newpage
\section{Numerical illustration}

Solve for the first $N$ arrivals. Stop once the slopes surround
zero and $z_N>S_a^{(N)}+|v|+a|t|$ at the truncated maximiser, using
$|w|$ instead of $a|t|$ at infinity. Every later constraint is slack
there by the Lipschitz bound for $d^2$. Localisation ensures termination almost surely. We average the conditional probabilities in
\eqref{eq:shift-fit}, integrating out the first waiting time.

\begin{center}
\begin{tikzpicture}[x=3.35cm,y=9.15cm,font=\small]
\foreach \y in {.2,.3,.4,.5}{
 \draw[black!16,line width=.35pt] (0,\y)--(3,\y);
 \node[left] at (0,\y) {$0\y$};
}
\draw[black!65,densely dashed] (0,.1463039)--(3,.1463039);
\node[left] at (0,.1463039) {$L$};
\foreach \x/\z/\y in {0/0.1/.491286,.477121/0.3/.474373,1/1/.421099,1.477121/3/.311167,2/10/.176847,2.477121/30/.148696,3/100/.147775}{
  \filldraw[fill=black,draw=white,line width=.4pt] (\x,\y) circle[radius=1.85pt];
  \node[below] at (\x,.134) {$\z$};
}
\node[right] at (3.19,.124) {$a$};
\node[above left] at (0,.505) {$P(a)$};
\end{tikzpicture}

\small Estimated fit probabilities. The horizontal scale is logarithmic.
\end{center}

The dots use two million simulated clouds shared across
all nine parameters including the endpoints. The estimates at zero
and infinity were $0.50004$ and $0.14647$. For nine means of independent
$[0,1]$ observations, a simultaneous $95\%$ sampling radius from
Hoeffding's inequality is $\sqrt{\log(360)/(4\cdot10^6)}<0.001214$.
At most four flagged trials per parameter affect a mean by at most
$0.000002$. The calculation presumes ideal random draws and accurate
unflagged decisions. The code uses floating-point arithmetic. Whether
$P$ decreases throughout the transition remains open.

\par\medskip\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
$a$ & 0 & 0.1 & 1 & 10 & 100 & $\infty$\\
\midrule
Estimate & .50004 & .49129 & .42110 & .17685 & .14777 & .14647\\
Standard error & .00025 & .00024 & .00022 & .00018 & .00016 & .00016\\
\bottomrule
\end{tabular*}
\par\medskip
\noindent\small
The \href{https://github.com/macklpgr/polygon-disk-transition/tree/v1/checks}{simulation and checks}
include the complete table, an independent vertex search for small
instances and a quadrature of \eqref{eq:slope}.
\par\end{document}